\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Height and width of the Sidorenko order on trees},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000077}\quad The order on trees\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}

\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000077}{Proofs and People\enspace / \enspace P000077}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Height and width of the Sidorenko order on trees\par}\vspace{4pt}
Order the unlabelled trees on $n$ vertices by $F\succeq H$ when $t(F,G)\ge t(H,G)$ for every host $G$. Write $t_n$ for their number and $h_n,w_n$ for the maximum sizes of a chain and an antichain. We obtain
\[
 n^{3/2}\ll h_n\ll n^3,\qquad
 \frac{t_n}{\sqrt n(\log n)^{O(1)}}\ll w_n\ll \frac{t_n}{\sqrt n}.
\]
A random homomorphism transports the sizes of the components cut off by edges. Refining this comparison to include information about rooted branches gives a strict statistic for every tree and a much smaller range of typical values for almost all trees.
\begin{center}
\begin{tikzpicture}

\foreach \i in {0,...,5}{\node[pt] (t\i) at (1.12*\i,0){};}
\foreach \i/\j in {0/1,1/2,3/4,4/5}{\draw[main] (t\i)--(t\j);}
\draw[accent,->] (t2)--(t3);
\node[pt] (u) at (1.12,.94){};\draw[main](t1)--(u);
\node[pt] (w) at (4.48,-.94){};\draw[main](t4)--(w);
\draw[under,dashed] (2.8,-.86)--(2.8,.86);
\node at (1.45,-.8) {$s_T(x,y)=4$};\node at (4.55,.8) {$s_T(y,x)=4$};
\node[above] at (t2){$x$};\node[above] at (t3){$y$};

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}Orient an edge and count vertices on the side of its tail. In a balanced transport between trees the source sizes mapping to a prescribed directed edge have that edge's size as their mean.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{How much can a homomorphism order distinguish?}

The number of unlabelled trees grows exponentially, with a polynomial correction given by Otter's asymptotic formula~\cite{Otter,Stufler}. Counting trees alone says little about the shape of a partial order on them. In the Sidorenko order, two trees are comparable only if one of two inequalities holds on \emph{every} host graph. Behague, Crudele, Noel and Simbaqueba~\cite{2305.16542} gave an effective comparison test and asked in their concluding remarks how long a chain or how wide an antichain can be. Their characterization provides the starting point here. We use a probability distribution on maps that sends each target vertex and edge one preimage on average.

Cut an oriented edge and record the size of the component at the tail. These sizes behave well under the random map, even though a particular map can fold the tree many times. Conditional on a target edge, the corresponding source sizes have its cut size as their mean. Squaring and averaging gives a monotone statistic closely related to the Wiener index, the sum of all pairwise distances. Indeed each edge contributes once for every pair it separates.

\why{Why a second statistic is essential.}
A tree with a central edge can carry two pairs of small attachments of equal sizes but different shapes. Moving the attachments between the two centres can preserve the entire multiset of cut sizes. We exhibit long chains in which this phenomenon persists. The moves are related to the lattice of partitions under majorization studied by Greene and Kleitman~\cite{Greene}. The missing information comes from the rooted shapes carried by the cuts. Refining the statistic gives a strictly monotone integer of polynomial range.

For width, the difficulty is to place the uniform measure on \emph{isomorphism classes}. A tree with several interchangeable branches can be generated by many apparently different choices. The upper bound handles the resulting symmetries explicitly. For the lower bound we restrict attention to typical trees and concentrate a shorter-range statistic. The numerical check on small orders is included to make the first equality case easy to inspect. No asymptotic assertion depends on the computation. For the corresponding optimization with a forest on the left and an arbitrary graph on the right, see~\cite[Theorem~1.1]{pnp-P000079}.
\section{Height and width of the Sidorenko order on trees}
\label{sec:width}
For two $n$-vertex trees write $F\succeq H$ if $t(F,G)\ge t(H,G)$ for every finite graph $G$. Let $t_n$ be the number of unlabelled trees of order $n$ and let $h_n,w_n$ be the maximum sizes of a chain and an antichain in this order. The question of estimating them appears in the
\href{https://arxiv.org/pdf/2305.16542\#page=38}{concluding remarks of Behague, Crudele, Noel and Simbaqueba} (BCNS).

\begin{theorem}\label{thm:nexttree}
As $n\to\infty$,
\[
 n^{3/2}\ll h_n\ll n^3,\qquad
 \frac{t_n}{\sqrt n(\log n)^{O(1)}}\ll w_n\ll \frac{t_n}{\sqrt n}.
\]
In particular the height is polynomially bounded and $w_n/t_n=n^{-1/2+o(1)}$.
\end{theorem}
The exponent of the height and the possible logarithmic loss in the width remain open. There are two quite different reasons why the order has this shape. Along a chain the sizes of the two sides of an edge satisfy a martingale identity. Independent changes of small branches, with symmetries taken into account, give the upper bound on the width. For the lower bound we use small branches again, this time to identify the positions of vertices in a typical tree.

\subsection{Transport of component sizes}
For $n\ge2$, a consequence of \href{https://arxiv.org/pdf/2305.16542}{BCNS, Theorem~2.15} is that $F\succeq H$ gives a random homomorphism $\phi:F\to H$ with expected preimage size one at every vertex and every edge. Indeed the linear program has optimum $n-1$. Its edge loads are at most one and sum to $n-1$, hence are one. Each map uses $n-1$ edges counted with multiplicity, so the weights sum to one, and then the vertex capacities are all tight as well.

For a directed edge $e=(x,y)$ of $T$, write $s_T(e)$ for the order of the component of $T-xy$ containing $x$. These numbers are uniquely specified by
\[
 s_T(e)+s_T(\overleftarrow e)=n,\qquad
 \sum_{e\text{ ending at }y}s_T(e)=n-1.
\]
For uniqueness, the difference of two solutions is an antisymmetric flow of divergence zero on a tree, hence vanishes by successive leaf removal. The assignment $f\mapsto \mathbb E\sum_{e:\phi(e)=f}s_F(e)$ satisfies the same equations on $H$, by the edge and vertex loads, respectively. Thus
\[
 \mathbb E\sum_{e:\phi(e)=f}s_F(e)=s_H(f).
\]
In particular, with a uniform directed edge of $F$ independent of $\phi$, its image is uniform on the directed edges of $H$ and its conditional mean side size given the image is the image side size. This proves monotonicity for every convex function of side size.

The Wiener index $W(T)$, the sum of distances over unordered pairs, is $\sum_e s_T(e)(n-s_T(e))$ over unoriented edges by counting separated pairs. Write $\delta_e=s_F(e)-s_H(\phi(e))$ using either orientation of each edge. Expanding the square, or taking conditional variances, gives
\begin{equation}\label{eq:wienernext}
 R:=W(H)-W(F)=\mathbb E\sum_{e\in E(F)}\delta_e^2.
\end{equation}
The complication for a height bound is that the component sizes by themselves need not identify a tree.

More generally, for a differentiable convex function $g$ with $g(n-x)=g(x)$ put
\[
 K_g(T)=\sum_{e\in E(T)}g(s_T(e)),\qquad
 D_g(x,y)=g(x)-g(y)-g'(y)(x-y).
\]
By the same martingale identity,
\begin{equation}\label{eq:nexttransport}
 K_g(F)-K_g(H)=\mathbb E\sum_{e\in E(F)}D_g(s_F(e),s_H(\phi(e))).
\end{equation}
Both expressions are independent of the orientations chosen. For each noncentral target edge below we orient the source edge to agree with the chosen target orientation.

\section{A strict rank with polynomial range}
Root a tree at its centroid if the centroid is unique. If it has two, remove their joining edge (the central edge) and root the two halves at these vertices. The usual centroid rule follows by moving towards a component of size greater than $n/2$ until there is none. A second centroid occurs exactly when a side has size $n/2$. Orient each noncentral edge from child to parent. Let $s_u$ be the size of the rooted subtree at $u$, $p_u=\min(s_u,n/2)$ and $\tau(u)$ its rooted isomorphism type. Nonroots have $s_u<n/2$ and roots have $p_u=n/2$.

Let $r_u(A)$ count the children of $u$ with type $A$, so $\sum_A|A|r_u(A)=s_u-1$. For $p>0$ and $t\ge1$ put
\[
 f_{p,t}(j)=
 \begin{cases}j^2/(2p)&0\le j\le p/t,\\
 j/t-p/(2t^2)&j\ge p/t,\end{cases}
 \quad
 \Phi_p(x)=\sum_A f_{p,|A|}(x_A),\qquad
 Q(T)=\sum_{u}\Phi_{p_u}(r_u).
\]
The derivative in coordinate $A$ lies between $0$ and $1/|A|$, so $0\le Q(T)\le n-1$. The linear continuation controls the price of a change of child type at a root.

Call an edge aligned when both it and its image are noncentral and the child maps to the child. Match the child vertices along aligned edges, counting preimages with multiplicity. We have the one-sided estimate
\begin{equation}\label{eq:nextdeficit}
 \mathbb E\sum_{u:\phi(u)=v} p_u\le p_v
 \qquad(v\in V(H)).
\end{equation}
At roots this follows from the vertex load. At a nonroot $v$, the expected number of unmatched preimages equals the expected number of unaligned hits on its parent edge. Both are one minus the expected number of matches at $v$. In the component-size identity for the edge directed from $v$ to its parent, matched hits contribute $p_u$ for the corresponding child $u$, while each unaligned hit contributes at least $n/2$. This proves the estimate since each unmatched preimage costs at most $n/2$. By the vertex loads, the same estimate holds when all $p$'s are capped at any positive constant.

The function $\Phi(p,x)=\Phi_p(x)$ is jointly convex and nonincreasing in $p$, since $f_{p,t}(j)=p f_{1,t}(j/p)$ is the perspective of a convex function. Put
\[
 D_\Phi(a,b)=\Phi(a)-\Phi(b)-\nabla\Phi(b)\cdot(a-b)\ge0.
\]
The expected linear terms in $p$ are nonnegative by \eqref{eq:nextdeficit}. With $v=\phi(u)$, this gives
\begin{equation}\label{eq:nextperspective}
 Q(F)-Q(H)\ge
 \mathbb E\sum_u\big[D_\Phi((p_u,r_u),(p_v,r_v))+
 \nabla_x\Phi(p_v,r_v)\cdot(r_u-r_v)\big].
\end{equation}
This also holds if we retain just a subset of coordinates and cap the $p$'s as above.

Expand the positive part of the linear sum over source children and the subtracted part over target children, equivalently over hits on their parent edges in expectation. The edge loads justify the latter replacement.
\begin{itemize}
\item For a hit on a central target edge there is no subtracted term. On an unaligned hit on the parent edge of $b$ the cost is at most $1/s_b$. The directed source size is at least $n/2$ and hence differs from $s_b$.
\item On an aligned edge with child $a$ mapping to child $b$, the two gradients are at the same target parent. The difference vanishes for equal types and is at least $-1/s_b$ otherwise.
\item For $s_a=s_b$ and different types on an aligned edge, the term at the child itself pays this cost. Both vectors are in the quadratic region at $p=s_b$, and
\[
 D_\Phi((s_b,r_a),(s_b,r_b))=\frac{\|r_a-r_b\|_2^2}{2s_b}\ge\frac1{s_b}.
\]
Their weighted sums coincide and the distinct integral vectors must differ in at least two coordinates. Each source child pays at most once.
\end{itemize}

Take
\[
 g(x)=x\log(x/n)+(n-x)\log((n-x)/n).
\]
We have $g''(x)=1/x+1/(n-x)\ge4/n$, so $D_g(x,y)\ge 2(x-y)^2/n$. For distinct integer side sizes with $y=s_b<n/2$, integrating the second derivative over the first unit from $y$ towards $x$ gives
\[
 D_g(x,y)\ge\frac1{2(y+1)}\ge\frac1{4y}.
\]
Hence $4(K_g(F)-K_g(H))$ pays for every remaining cost above. If $R>0$, the score $5K_g+Q$ decreases by at least $2R/n\ge2/n$, using integrality of the Wiener index.

Suppose $R=0$. Almost surely every split size is preserved, central edges correspond and all other edges are aligned. Indeed the expected number of hits on a central edge is one if it exists. No nonroot maps to a root and the vertex loads imply that roots map to roots almost surely. In the bicentral case their images are distinct. If $F\not\cong H$, in every such map one root has a different child vector from its image. These two vectors $x,y$ have equal weighted sum at most $n-1$. With $p=n/2$, choose one coordinate where $x$ is larger and one where $y$ is larger. For at least one of them, of weight $t$, the smaller count is at most $p/t-1/2$. Otherwise each contributes more than $p$ to the weighted sum of $(x+y)/2$. On this coordinate the interval between counts contains at least $1/2$ unit of the quadratic region. Integrating the second derivative $1/p$ there with the linear weight in Taylor's formula, in either direction, gives $D_\Phi((p,x),(p,y))\ge1/(8p)=1/(4n)$. There were no charges against this root term.

We conclude that $5K_g+Q$ decreases by at least $1/(4n)$ at every strict step. Its range is $O(n^2)$ since $-n\log 2\le g\le0$ and $0\le Q\le n-1$. This proves the height upper bound.

\section{Long chains even when every edge statistic ties}

\begin{proposition}
There is a chain of length $\Omega(n^{3/2})$ in which \emph{the entire multiset of component sizes over directed edges is constant}.
\end{proposition}
Thus a strict rank cannot depend only on these sizes. The moves below are the classical dominance moves on integer partitions. Compare \href{https://www.sciencedirect.com/science/article/pii/S0195669886800130}{Greene and Kleitman} on longest chains for majorization.

\begin{proof}
There are two ways to spend two new vertices at a base vertex. Attach two leaves (choice A), or attach a path of length two (choice B). Given the image $y$ of the base in a host, their contributions are
\[
 a(y)=d(y)^2,\qquad b(y)=\sum_{z\sim y}d(z).
\]
Take a centre with $q=\lfloor\sqrt n/4\rfloor$ neighbours $v_i$ and put $M=4q$ choices at each $v_i$, of which $j_i$ are A and the rest B. Attach any remaining $n-1-q(1+2M)$ vertices as leaves at the centre. For large $n$ the centre is the unique centroid, and the multiset of $j_i$ determines and is determined by the tree. The $q$ branches all have equal order. Keeping $\sum_i j_i$ fixed preserves the counts of each kind of small edge split as well, since each choice contributes the same two splits wherever it occurs.

For each possible centre image $x$, the homomorphism count is a fixed factor times $\prod_i m_{j_i}$, where
\[
 m_j=\sum_{y\sim x} a(y)^j b(y)^{M-j},\qquad 0\le j\le M .
\]
This sequence is log-convex by Cauchy--Schwarz. Begin with $j_i=4(q-i)$ and whenever $j_i-j_{i+1}\ge2$ move one A choice from $i$ to $i+1$ in exchange for one B. The product weakly decreases for every $x$. The entries stay nonincreasing and the distinct trees give strict steps in the order.

Each move decreases $\sum_{i<k}(j_i-j_k)$ by two. Initially this sum is $4\sum_{i<k}(k-i)$ and at termination it is at most $\sum_{i<k}(k-i)$. This proves the claimed length.
\end{proof}

\paragraph{A ten-vertex example.}
Start with a central edge. Put AA at one end and BB at the other in $F$, and AB at both ends in $H$. For an unordered host edge $xy$, the difference of the homomorphism counts over its two orientations is
\[
 (a(x)b(y)-a(y)b(x))^2.
\]
Hence $F\succeq H$, strictly as seen in a three-vertex path host. The smaller sides have sizes $1,1,1,1,1,1,2,2,5$ in each tree, giving $W(F)=W(H)=111$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=.96]
\foreach \x/\cap in {0/F,6.25/H}{
\begin{scope}[xshift=\x cm]
\draw[accent] (-.7,0)--(.7,0);
\foreach \s in {-1,1}{
\node[pt] at (.7*\s,0){};
\foreach \j in {-1,1}{
\pgfmathtruncatemacro{\flag}{ifthenelse(\x==0,\s,\j)}
\ifnum\flag<0
\foreach \z in {-.33,.33}{
\draw[main] (.7*\s,0)--({1.6*\s+\z},.96*\j)node[pt]{};}
\else
\draw[main] (.7*\s,0)--(1.33*\s,.61*\j)node[pt]{}--(2*\s,\j)node[pt]{};
\fi}}
\node at (0,-1.33){$\cap$};
\end{scope}}
\end{tikzpicture}
\caption{The same central cut and the same four attachments in two arrangements. The edge-cut sizes agree, but the attachment types distinguish the two trees.}\end{figure}

\paragraph{Numerical check.}
For a check independent of the inequalities above, solve the load feasibility program on every ordered pair of distinct trees. One can use just a probability vector on $V(H)$ for each source vertex and a coupling supported on the directed edges of $H$ for each source edge, with the specified marginals. Since the source is a tree these couplings extend to a joint law by conditional sampling outwards from a root. Set the total vertex and unoriented edge loads to one. The accompanying \texttt{Check\_Tree\_Order.py} implements this check. The table records floating-point results from HiGHS. The proof is independent of the table. The last row counts strict comparisons with equal Wiener index.
\[
\begin{array}{c|rrrrrrr}
 n&4&5&6&7&8&9&10\\ \hline
 t_n&2&3&6&11&23&47&106\\
 \text{strict comparisons}&1&3&13&34&134&357&1496\\
 h_n&2&3&5&6&8&10&13\\
 w_n&1&1&2&4&8&16&34\\
 \text{ties}&0&0&0&0&0&0&1
\end{array}
\]
The computed heights use longest paths in the transitive relation, and widths use maximum matching by Dilworth's theorem. The variance identity and strict score inequality were checked on every feasible pair.

\section{Antichains in the presence of automorphisms}
Use two rooted trees $A,B$ on five vertices. Each root has two children. For $A$ they have one leaf each, and for $B$ they have two and zero. At each possible root image $x$ the rooted count for $B$ dominates that for $A$ by
\[
 d(x)\sum_{y\sim x}d(y)^2\ge\left(\sum_{y\sim x}d(y)\right)^2.
\]
For $n>10$ all five-vertex sides of single-edge cuts are disjoint, as is seen by orienting towards a centroid. A side of type $A$ or $B$ rooted at its attachment is a slot. Collapse each to a marked vertex. Filling the slots again creates precisely the original slot positions, since outside split sizes are unchanged and an internal cut separates fewer than five vertices on its smaller side.

Fix one such marked skeleton. Unlabelled trees above it are binary fillings modulo its automorphism group $\Gamma$. The preimage of any antichain is an antichain of fillings in the Boolean order. A strict inclusion gives comparable trees by the rooted inequality and distinct trees by the number of $B$ slots. A permutation $\gamma\in\Gamma$ with $k$ cycles on slots fixes a cube of $2^k$ fillings, ordered on the cycles. If it has at least $cn$ fixed slots, Sperner's theorem bounds the fixed antichain by $O(2^k/\sqrt n)$ for fixed $c>0$. Burnside's lemma summed over skeletons bounds this contribution by $O(t_n/\sqrt n)$.

The contribution of all permutations with fewer fixed slots, even counting all their fixed fillings, is exactly
\[
 \sum_{|T|=n}\Pr_{g\in\operatorname{Aut}(T)}
       (g\text{ fixes fewer than }cn\text{ slots}),
\]
where the sum is over unlabelled trees and $g$ is uniform. Indeed summing over each orbit of fillings changes the group average into an average on the stabilizer of a representative. Every stabilizing permutation lifts to a tree automorphism with the same number of choices for the internal isomorphisms.

\subsection{Exponentially few exceptions}
Write $T(z)$ for the ordinary generating function for rooted unlabelled trees and $\rho$ for its radius. We use the classical Otter estimates $T(\rho)=1$, $\rho<1$, $[z^n]T(z)\sim C_0\rho^{-n}n^{-3/2}$ and $t_n\sim C\rho^{-n}n^{-5/2}$, for example as reviewed by \href{https://dmtcs.episciences.org/articles/17264/download}{Stufler}. A tree admitting an automorphism without a fixed vertex has two identical rooted halves, since its central edge must be swapped. There are at most $[z^{n/2}]T(z)$ such trees for even $n$, exponentially negligible.

For automorphisms with a fixed vertex, upper bound the exceptional count by marking any such vertex. By orbit--stabilizer this gives a sum over unlabelled rooted trees of probabilities under the uniform root stabilizer. Every fixed vertex whose fringe subtree is $A$ or $B$ identifies a fixed slot for $n>10$, even though some slots may be lost upon rooting. Let $F(z,u)$ count rooted unlabelled trees, weighting each by the average of $u^X$, where $X$ counts fixed vertices with such fringe subtrees. For $0<u<1$,
\[
 F(z,u)=z\exp\left(F(z,u)+\sum_{j\ge2}T(z^j)/j\right)+2(u-1)z^5.
\]
Indeed equal branches at the root are uniformly permuted. A fixed branch recurses with an independent uniform automorphism, while a cycle of $j\ge2$ branches has no fixed vertices. Summing over multiplicities uses the permutation cycle index $\sum_{m\ge0}\mathbb E_{\pi\in S_m}\prod_j a_j^{c_j(\pi)}=\exp(\sum_j a_j/j)$ as a formal series with $a_j$ of order at least $j$, where $c_j$ counts $j$-cycles. The correction marks the root in the two exceptional types, which contain no proper marked fringe.

Now $F(\rho,u)<T(\rho)=1$ by coefficientwise comparison with strict loss at order five. The derivative of the right hand side in $F$ at $\rho$ is strictly below one, by comparison with the equation at $u=1$. The tail is analytic near $\rho$. The implicit function theorem gives analyticity there and Pringsheim's theorem gives radius greater than $\rho$. Fix $r$ strictly between these radii. The exceptional rooted sum is bounded by $u^{-cn}F(r,u)r^{-n}$, exponentially smaller than $t_n$ when $c>0$ is sufficiently small. This proves the upper bound on the width.

\section{Short paths between identifiable branches}

For the lower bound on the width we need a score that separates comparable trees on a set containing a positive proportion of all trees, with much smaller fluctuations than the score used for height. Put
\[
 L=\lceil C\log n\rceil,\qquad K=L^2,\qquad P=2KL
\]
for a sufficiently large constant $C$. We take $n$ large enough that $2P<n$. Call an edge small if one side has size at most $K$. Otherwise call it large. The rooted tree on the smaller side of a small edge, rooted at the endpoint on that side, is its branch. Mark the root of each such branch with size in $[L,K]$, using its full rooted isomorphism type as the mark.

Call a tree typical if it satisfies the following conditions.
\begin{enumerate}
\item The maximum degree is at most $L$.
\item The marks are all distinct.
\item Every path of length $K$ has an internal vertex at which an edge off the path leads into a branch of size in $[L,K]$.
\end{enumerate}

We show that all but $o(t_n)$ trees are typical. To handle degree, root the tree at a vertex of degree greater than $L$. For some fixed $a\in(1,1/\rho)$ the sum over all unlabelled rooted trees $R$ of $\rho^{|R|}a^{d(\mathrm{root})}$ is
\[
 \rho\exp\left(\sum_{j\ge1}a^j T(\rho^j)/j\right)<\infty.
\]
This bounds the number of exceptions by $O(\rho^{-n}a^{-L})$. Two branches of the same size $k\in[L,K]$ are disjoint, by the centroid orientation. If their types are equal, delete both, recording the two attachment vertices of the remainder, which may coincide. Recording one copy of the branch suffices to recover the tree. This gives at most
\[
 n^2\sum_{k=L}^K t_{n-2k}[z^k]T(z)\ll n^2\rho^{-n}\rho^L
\]
exceptions, also $o(t_n)$.

Finally put $B(z)=\sum_{k=L}^K z^k[z^k]T(z)$. A path violating the last condition can be distinguished and oriented. Each endpoint has arbitrary off-path branches. Each internal vertex has only off-path branches of orders outside $[L,K]$. The sequence of these rooted trees determines the entire tree. The number of exceptions is therefore at most the coefficient of $z^n$ in
\[
 T(z)^2\left[z\exp\left(\sum_{j\ge1}\frac{T(z^j)-B(z^j)}{j}\right)\right]^{K-1}.
\]
Evaluating at $\rho$ and using $T(\rho)=1$ gives a bound of
$\rho^{-n}\exp(-(K-1)B(\rho))$. The rooted Otter estimate gives
$B(\rho)\gg L^{-1/2}$, so this is $o(t_n)$ as well.

The large edges of a typical tree, with their endpoints, form a nonempty subtree, called its core. Indeed all edges between large edges are large. If no edge were large, the components at a centroid would have at most $K$ vertices each, giving $n\le1+LK$. Each side of a large edge contains a marked vertex. Starting on that side, descend away from the edge until reaching a subtree of size at least $L$ whose child subtrees all have size less than $L$. Its size is at most $1+L(L-1)\le K$. Moreover from any core vertex, in the direction of any incident core edge, there is a marked vertex at distance at most $K$. Otherwise the first $K$ steps on a shortest such path give a contradiction to the third condition, since the off-path branch would have a marked root at distance at most $K$. In particular each core edge and each pair of incident core edges lie on a path of length at most $2K$ between marked vertices.

\section{A local score on typical trees}

Use the same centroid rooting as before. Put $b_u=\min(s_u,P)$ and let
\[
 g_0(x)=(K+1-x)_+^2+(K+1-n+x)_+^2,\qquad
 S(T)=2K_{g_0}(T)+\sum_{u\in V(T)}\sum_{|A|\le K}\frac{r_u(A)^2}{2b_u},
\]
where $z_+=\max(z,0)$. Suppose $F,H$ are typical and $F\succeq H$. For a homomorphism $\phi$ in the transport argument, count one error for each source edge such that at least one of it and its image is small, unless both are small, aligned, and have identical rooted branches. Write $J(\phi)$ for the number of errors.

\begin{lemma}\label{lem:nextlocal}
For typical trees as above,
\[
 S(F)-S(H)\ge\frac{\mathbb E J(\phi)}{PK}.
\]
\end{lemma}
\begin{proof}
Use \eqref{eq:nextperspective} with the cap $P$ and just the coordinates of order $t\le K$. All observed vectors are in the quadratic region. Indeed if $b_u=s_u$, then $t r_u(A)\le s_u-1$, while if $b_u=P$, then $t r_u(A)\le KL=P/2$. Thus the vertex term of $S$ is exactly the corresponding sum of $\Phi$'s. In either case the derivative of a coordinate of order $t$ is at most
\[
 \frac{1}{t}-\frac{1}{Pt}.
\]

If an error has distinct directed side sizes $x,y$, then $D_{g_0}(x,y)\ge1$. To see this, one of the two sizes is within $K$ of an endpoint of $[0,n]$. The unit interval from that size towards the other has second derivative at least two in its interior. Integrating in Taylor's formula proves the claim in either direction. Hence the edge term of $S$ pays at least two, whereas any subtracted gradient on that hit costs at most one.

Every remaining error is aligned with children $a,b$ of the same size $t\le K$ and different types. All coordinates at these children are retained, so the divergence there is at least $1/t$ as in the height argument. This exceeds the possible cost at the parent by at least $1/(Pt)\ge1/(PK)$. Each source child pays at most once. On hits between large edges there is no cost, and on aligned hits between identical small branches the gradients cancel. Combining the bounds gives the lemma.
\end{proof}

\begin{proposition}\label{prop:nexttypical}
If the typical trees $F,H$ are nonisomorphic and $F\succeq H$, then
\[
 S(F)-S(H)\ge \frac{1}{10PK^2}.
\]
\end{proposition}
\begin{proof}
Suppose instead that the difference is smaller. By Lemma~\ref{lem:nextlocal}, $\mathbb E J(\phi)<1/(10K)$. Call a map successful if $J(\phi)=0$. Its probability is greater than $1-1/(10K)$. On success every marked vertex maps to the unique vertex with the same mark. The sets of marks coincide. Indeed every source mark occurs in the target by existence of a successful map. If a target mark were absent in the source then every hit on its corresponding edge would be an error, forcing expected error count at least one.

Consider two marked vertices in $F$ at distance $d\le2K$. Their prescribed images in $H$ are at distance $d'\le d$. If $d'<d$, every successful map sends the source path to a walk passing through all $d'+1$ vertices of the target path and visiting at least one of these vertices twice. Indeed an excursion off the path must return to its starting vertex since $H$ is a tree. The expected number of preimages of this target path is $d'+1$ by the vertex loads, whereas successful maps alone contribute more than
\[
 (1-1/(10K))(d'+2)>d'+1.
\]
Thus $d'=d$ and every successful map takes the entire path bijectively to the unique target path, with the images prescribed independently of the map.

Every core edge of $F$ lies on such a path, so all successful maps agree on the core and send its edges to core edges of $H$. Every pair of successive core edges also lies on such a path. Therefore the core map is locally injective and hence injective, since a nonbacktracking walk in a tree cannot repeat a vertex. It covers the target core. In fact every target core edge separates two marked vertices, and the source path between their corresponding marks must hit that edge. On success only a large edge can do so.

Finally, fix a source core vertex $u$ with prescribed image $v$ and a branch type $A$ of size at most $K$. Every successful map takes all $r_u(A)$ corresponding child edges to the $r_v(A)$ corresponding target edges. By edge loads,
\[
 r_v(A)\ge (1-1/(10K))r_u(A).
\]
Since $r_u(A)\le L$, integrality gives $r_v(A)\ge r_u(A)$. All vertices off the core are partitioned into the small branches attached directly to the core. The two cores have equal size, so summing these inequalities with weights $|A|$ forces equality throughout. The core isomorphism now extends to the whole tree, a contradiction.
\end{proof}

\section{Concentration of the truncated score}\label{sec:treeconcentration}
Here are details of the concentration estimate used above. Write $L=C\log n$ rounded to an integer, $K=L^2$, $P=2KL$, and let $\mathcal R$ range over unlabelled rooted trees, with $\mathcal R_v$ the fringe at $v$. On rooting an arbitrary tree, count the score by adding at each vertex a function $a(\mathcal R_v)$ of the fringe. Give the root of a fringe of size $s$ the edge contribution $2(K+1-s)_+^2$, and the child contribution
\[
 \frac{\sum_{|A|\le K}\min(r(A),L)^2}{2\min(s,P)}
\]
where $r(A)$ is the multiplicity of the rooted child type $A$. To keep the toll bounded on \emph{all} trees, set the child contribution to zero if the total number of children of size at most $K$ exceeds $L$. There is no change on trees of maximum degree at most $L$.

For $n>2P$ this rooted sum differs from the centroid score by at most $(\log n)^{O(1)}$, uniformly over such trees and all choices of root. Indeed the only small edge sides counted in the wrong direction contain the new root. Those of size at most $P$ are nested and number at most $P$. Only at their endpoints or at the old and new roots can a child of size at most $K$ enter or leave the count or the capped denominator change. The central edge, if present, has two large sides. A root contribution for the edge above the whole tree is zero.

We show that for some real $\mu=\mu_n$, all but $o(t_n)$ free trees of maximum degree at most $L$ have score in an interval
\begin{equation}\label{eq:treeinterval}
 \mu n\ \pm\ \sqrt n\,(\log n)^{O(1)}.
\end{equation}
The constants may depend on $C$. The proof below includes uniformity as the truncation grows.

Use the rooted series $T(z)$ above. For a series $B$ write $\|B\|_*=\sup_{j\ge0}(j+1)^{3/2}\rho^j|[z^j]B|$. Products satisfy $\|B_1B_2\|_*\ll\|B_1\|_*\|B_2\|_*$ by splitting the convolution in half. We will also use
\[
 \|T\|_*+\left\|\frac{1-z/\rho}{1-T(z)}\right\|_*<\infty,
 \qquad [z^j]\frac1{1-T(z)}=O(\rho^{-j}(j+1)^{-1/2}).
\]
For clarity, these follow from the ordinary square-root expansion of the rooted tree series. In $T e^{-T}=z\exp(\sum_{j\ge2}T(z^j)/j)$ the right side is analytic near $\rho$ with positive derivative, and the left side has a simple critical point at $T=1$. This yields a convergent expansion in $\sqrt{1-z/\rho}$ with nonzero linear coefficient. Elsewhere on the circle $|T(z)|<1$ by strict triangle inequality, so there is analytic continuation there. The standard transfer theorem for algebraic singularities gives precisely the stated estimates.

Write $B_0=(\log n)^{O(1)}$ in bounds, allowing its exponent to increase. For $g=a-\mu$ put
\[
 X(\mathcal R)=\sum_{v}g(\mathcal R_v),\qquad
 A(z)=\sum_{\mathcal R} X(\mathcal R)z^{|\mathcal R|},\quad
 V(z)=\sum_{\mathcal R} X(\mathcal R)^2 z^{|\mathcal R|}.
\]
First take $\mu=0$. The series for the root toll has the form $TB+E$. Here $E$ is a polynomial of degree at most $P$ and $B$ is obtained by taking the expectation of the toll with denominator $P$ (before the factor two) and zero edge term under independent geometric multiplicities for the child types of size at most $K$. Specifically the weight for a count $j$ at type $R$ is $(1-z^{|R|})z^{j|R|}$. The rooted multiset identity proves this formula, with $E$ correcting the toll at orders at most $P$. The total absolute coefficient sums of $B,E$ weighted by $r^j$, $r=\rho(1+1/P)$, are $O(B_0)$. Indeed for $B$ the bound is the supremum of the toll times
\[
 \prod_{|R|\le K}\frac{1+r^{|R|}}{1-r^{|R|}}=O(1)
\]
since $\sum_{|R|\le K} r^{|R|}\le eT(\rho)$. For $E$ use the bounded correction on trees of size at most $P$. Subtracting a constant $\mu$ simply replaces $B$ by $B-\mu$.

Summing child contributions with their multiplicities gives
\[
 A=TB+E+T\left(A+\sum_{j\ge2}A(z^j)\right).
\]
The tail is analytic with absolute coefficient sum $O(B_0)$ at $r$ when $|\mu|\le B_0$, by $|X(\mathcal R)|\le O(B_0)|\mathcal R|$ and $r^2<\rho$ bounded away from $\rho$. Choose $\mu$ so that $B(\rho)+E(\rho)+\sum_{j\ge2}A(\rho^j)=0$. This is linear in $\mu$ with coefficient $-1-\sum_{j\ge2}\rho^j T'(\rho^j)<-1$, so $|\mu|\le B_0$ as required. With $D=B+\sum_{j\ge2}A(z^j)$ we have
\[
 A=-D+\frac{D+E}{1-z/\rho}\frac{1-z/\rho}{1-T}.
\]
The first quotient has star norm $O(B_0)$, since its scaled coefficients are tails of the series for $D+E$ at $\rho$ and hence $O(B_0(1+1/P)^{-j})$. The same norm bound holds for $D$ and thus for $A$.

To check the second moment, let $Y$ be the sum of the $X$'s on the children of the root. Write $C_1,C_2$ for the ordinary series with respective weights $gY$ and $g^2$ at the root. Expanding $(g+Y)^2$ gives
\[
 (1-T)V=C_2+2C_1+
 T\left[\left(\sum_{j\ge1}A(z^j)\right)^2+
               \sum_{j\ge2}jV(z^j)\right].
\]
Indeed for a geometric count with parameter $z^{|R|}$ the mean is $\sum_{j\ge1}z^{j|R|}$ and the variance is $\sum_{j\ge1}jz^{j|R|}$. The tail involving $V$ satisfies the same analytic bound as before using the crude square bound. Also $\|C_2\|_*\le O(B_0)$ directly.

For $C_1$ first replace $g$ by the toll depending only on the small counts, including the constant $-\mu$. The correction is supported on orders at most $P$ and has norm $O(B_0)$ because $|Y|\le O(PB_0)$ there. By independence the large children contribute
\[
 TB\left(\sum_{j\ge1}A(z^j)-
       \sum_{|R|\le K}X(R)\frac{z^{|R|}}{1-z^{|R|}}\right).
\]
The second sum in parentheses has absolute coefficient sum $O(B_0)$ at $r$, since $|X(R)|\le O(KB_0)$ for these types. The small children contribute $T$ times the geometric expectation of the toll times their weighted sum. Its absolute coefficient sum before multiplication by $T$ is bounded by the same product estimate as for $B$, with an additional factor at most $\sum_{|R|\le K}|X(R)|r^{|R|}/(1-r^{|R|})=O(B_0)$. Hence $\|C_1\|_*=O(B_0)$.

The right hand side of the second moment identity now has star norm $O(B_0)$. Convolving with $1/(1-T)$ gives $[z^n]V=O(B_0\rho^{-n}/\sqrt n)$. The rooted mean square is therefore $O(nB_0)$ by the rooted tree asymptotic. Choosing the logarithmic power sufficiently large in \eqref{eq:treeinterval}, Chebyshev's inequality leaves $o(\rho^{-n}n^{-3/2})$ exceptional rooted trees.

Finally, except for $o(t_n)$ free trees there are at least $cn/2$ inequivalent rootings. Indeed the automorphism estimate in the upper bound shows that for almost every free tree at least half the automorphisms fix at least $cn$ slots, hence at least that many vertices. The average number of fixed vertices is the number of vertex orbits. A free tree outside the slightly enlarged interval would give at least $cn/2$ exceptional rooted trees unless it belongs to this negligible set. This proves \eqref{eq:treeinterval}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:nexttree}]
All but $o(t_n)$ trees are typical and have score in \eqref{eq:treeinterval}. Divide that interval into subintervals of length at most $1/(20PK^2)$. By Proposition~\ref{prop:nexttypical}, the typical trees in each subinterval form an antichain. There are at most $\sqrt n(\log n)^{O(1)}$ subintervals, giving the asserted lower bound on $w_n$.
\end{proof}

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{5pt}
\bibitem{2305.16542} Natalie Behague, Gabriel Crudele, Jonathan A. Noel, Lina M. Simbaqueba, \emph{Sidorenko-Type Inequalities for Pairs of Trees}. \arx{2305.16542} (2023).
\bibitem{Greene} C. Greene and D. J. Kleitman, \href{https://doi.org/10.1016/S0195-6698(86)80013-0}{\emph{Longest chains in the lattice of integer partitions ordered by majorization}}. European J. Combin. \textbf{7} (1986), 1--10.
\bibitem{Otter} R. Otter, \emph{The number of trees}. Ann. of Math. \textbf{49} (1948), 583--599.
\bibitem{Stufler} B. Stufler, \href{https://dmtcs.episciences.org/articles/17264/download}{\emph{Probabilistic enumeration and equivalence of nonisomorphic trees}}. \arx{2305.16453}.
\bibitem{pnp-P000079} \projectref{P000079}{Forest domination exponents and their attainment}{}
\end{thebibliography}
\end{document}